\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,microtype,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem*{theorem}{Theorem}
\title{Two-digit squares that remain square after a digit shift}
\author{Aafi Khan Malek\\\small Independent researcher}
\date{5 December 2026}
\begin{document}
\maketitle
Himesh Neupane's OEIS entry A402459 records 23 as the first odd base in
which adding one to each digit of a two-digit square gives another square.
In base 23 the example is $(1,2)\mapsto(2,3)$, or $25\mapsto49$.
We determine exactly which bases admit such a pair.

\begin{theorem}
An integer base $b\ge2$ admits a two-digit square whose digits can both
increase by one without a carry to give a square if and only if
either $b$ is even and $b\ge4$, or $b\equiv3\pmod4$ and $b\ge23$.
\end{theorem}
\begin{proof}
Write $x^2=ub+v$, with $1\le u\le b-2$ and $0\le v\le b-2$.
The shifted square satisfies $y^2-x^2=b+1$. Base 2 has no eligible leading
digit. If $b=2t\ge4$, take $x=t$ and $y=t+1$. The digits of $x^2$ are
$(s,0)$ if $t=2s$, and $(s,2s+1)$ if $t=2s+1$. Both allow the shift.

Suppose $b$ is odd. The two squares have the same parity, so their difference
is divisible by 4. Hence $b\equiv3\pmod4$ and $y\ge x+2$, giving
$4x+3\le b\le x^2$. For $b<23$ in this residue class we have $x\le4$,
and none of $x=0,\ldots,4$ satisfies $4x+3\le x^2$.

Conversely write $b=16a+23+4r$ with $a\ge0$ and $r\in\{0,1,2,3\}$.
Take $x=4a+5+r$ and $y=x+2$. The leading digit of $x^2$ is $a+1$.
Direct multiplication gives the following units digit.
\[
\begin{array}{c|cccc}
r&0&1&2&3\\ \hline
v&a+2&5a+9&9a+18&13a+29
\end{array}
\]
In every column both digits are at most $b-2$. Since $y^2-x^2=4x+4=b+1$,
incrementing both digits gives $y^2$.
\end{proof}
\paragraph{Verification and scope.}
Lean 4 checks the equivalence from the positional digit definition.
An independent integer-square-root search tests every base from 2 through
1000. This classification treats exactly two digits. The conjecture about
base three and unrestricted digit length remains open in the source.
OpenAI Codex assisted with the search, argument, formalization and writing.

\smallskip\noindent H. Neupane, \emph{OEIS A402459} (2026).
\url{https://oeis.org/A402459}.
\end{document}